\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm}
\usepackage[margin=25mm]{geometry}
\usepackage{microtype,xcolor,fancyhdr,hyperref}
\definecolor{ink}{HTML}{153C46}
\definecolor{lake}{HTML}{006862}
\hypersetup{colorlinks=true,linkcolor=lake,citecolor=lake,urlcolor=lake,
pdfauthor={Xiao Yichen},
pdftitle={State complexity of Fibonacci shifts and minimal linear representations}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\newcommand{\fr}[1]{\{#1\}}
\title{State complexity of Fibonacci shifts and minimal linear representations}
\author{Xiao Yichen}
\date{}
\makeatletter
\renewcommand{\@maketitle}{%
\noindent{\sffamily\color{lake}\textbf{AUTOMATA AND WORDS }\hfill PREPRINT}
\par\bigskip
\noindent{\LARGE\bfseries\color{ink}State complexity of Fibonacci shifts\\[3pt]
and minimal linear representations\par}
\medskip
\noindent\textit{\@author}\par%
}
\makeatother
\begin{document}
\maketitle
\thispagestyle{fancy}
\begin{abstract}
Let $N(s)$ denote the minimum number of states needed to generate
the shift by $s$ of the Fibonacci word from most-significant-digit-first
Zeckendorf inputs. We prove the digit formula of Korea Superintelligence
Labs (Conjecture~6.4) for every $s\ge 2$. The two smaller values are
$N(0)=2$ and $N(1)=3$. Our lower bound separates each required pair
of prefixes by a suffix legal after both. We determine the distribution
of $N(s)$ on full digit blocks and up to arbitrary cutoffs. The mean
excess over digit length tends to $2+\phi$, where $\phi$ is the golden
ratio. The accumulated shortfall divided by the final digit length
has limit set $[2,3]$. The sequence $N$ is Fibonacci-regular.
Its least linear dimension over the nonnegative integers is six on
legal shift words and nine if illegal words must give zero. The same
dimensions hold over commutative semirings distinguishing consecutive
numerals. With both addition and multiplication capped at five, the
dimensions are two and three.
\end{abstract}

\section{The question}
Let $F_0=0$, $F_1=1$, $F_{j+2}=F_{j+1}+F_j$. Read binary digits from the
most significant end with weights $F_2,F_3,\ldots$ from the right. A legal
word has no consecutive ones. Leading zeros are allowed and the empty word
represents zero. Denote the value of a legal word $w$ by $[w]_F$.
Let $f=01001010\cdots$ be the fixed point of
$0\mapsto 01$, $1\mapsto0$. Write $N(s)$ for the least number of states of
a deterministic automaton with output which on every legal input of value
$i$ returns $f(i+s)$. It must have a defined run on every legal word.
On other inputs no condition is imposed. Our upper construction can leave
illegal transitions undefined. The same count holds if illegal inputs must
fail and we count only live states, or if transitions are total and illegal
inputs may have arbitrary outputs.

Moradi, Popoli, Shallit and Vukusic~\cite{mpsv} give an interval
construction of logarithmic size in this reading order and an exact
count in the opposite order for shifts at least five. These are
Theorems 3 and 2 in the arXiv v1 PDF, respectively
(Theorems 4.1 and 3.2 in the \href{https://arxiv.org/html/2603.18858v1}{HTML version}).
Korea Superintelligence Labs~\cite[Theorems 5.1 and 6.1]{ksl} determine
the minimum at 112 shifts and give a digit formula for the 110 of
these shifts that are at least two. They propose it in general in
Conjecture~6.4 and give its upper bound in Remark~6.5.
Their Remark~6.3 also reports a common-continuation computation through
$4000$ and construction checks through $20000$. We prove the general lower bound.
Our lower bound works even when a competing machine may process illegal
words arbitrarily. A suffix that makes just one of the inputs illegal
cannot by itself separate two prefixes in this model.

\begin{theorem}\label{main}
We have $N(0)=2$ and $N(1)=3$. For $s\ge2$ let $k$ be the length of its
Zeckendorf expansion without padding and put $S_k=F_{k+2}-1$. Write
$\nu(d)$ for the smallest Fibonacci index present in the expansion of
$d>0$, with indices starting at 2. Set $\nu(0)=k$ within this block. Then
\[
             \boxed{\,N(s)=k+\nu(S_k-s)\,}.
\]
\end{theorem}
For example, the five-digit block ends at $12$. At $s=10$ the deficit
is $2=F_3$, so eight states suffice and are necessary. The full block
illustrates the oscillation and the convention at zero.
\[
\begin{array}{c|rrrrr}
s&8&9&10&11&12\\
S_5-s&4&3&2&1&0\\
N(s)-5&2&4&3&2&5\\ \hline
N(s)&7&9&8&7&10
\end{array}
\]
Our interval proof gives a count by two finite orbits. Converting this
count to digits leads both to an explicit distribution and to linear
representations of $N$. The distribution also explains how terminating
a sample inside a block affects the mean and each tail. In the linear
problem the input encodes the \emph{shift} $s$, whereas a generator
counted by $N(s)$ reads the \emph{position} $i$. The distinction
between legal input and zero extension changes the minimum dimension
of a linear representation, even though restricting the generator's
domain to legal positions leaves the minimum state count unchanged.

The window constructions of Moradi, Rampersad and Shallit
\cite[Theorem~13]{mrs} and He~\cite[Section~3]{he} give another
perspective. In particular, He's extension to alphabet size two gives a
finite factor test for the exact-domain minimum here. The digit formula
and a lower bound using only common legal continuations require further
arguments. We do not assume an identification of the cuts in different
constructions, or use a solver for the consistency lemmas of~\cite{mpsv}.

\paragraph{Conventions and scope.}
In \cite[Definition 2.1 and Conjecture 6.4]{ksl} the symbols
$c,\mathrm{sc}(c),|(c)_F|$ correspond to $s,N(s),k$ here.
Both conventions use $F_2=1$ for the rightmost digit and allow
arbitrarily many leading zeros on the input. A deficit of zero receives
the block length. In the \texttt{FibShift} development F1 of Section~\ref{sec:formal},
digits are stored units first, but a run on a list first processes the
tail. The convention of reading from the most significant end is thus
unchanged. Our theorem and the linear representations answer questions
(1) and (3) of \cite[Section 8]{ksl}. We prove consistency for our
rotation cuts directly. No assertion about literal identity with each
earlier partition or about Tribonacci shifts is required.

\section{Digits act on a rotation}
Set $\beta=(\sqrt5-1)/2$, $\alpha=\beta^2=1-\beta$ and $\phi=1/\beta$.
Use $x_i=\fr{(i+1)\alpha}$ and $t_m=\fr{m\beta}$ for $i\ge0$, $m\ge1$.
Braces denote fractional parts and $[P]$ is one or zero according as $P$ is true or false. The $x_i$ are dense by irrational rotation.
Equality with $t_m$ would make $(i+1+m)\beta$ integral. Write
$I_0=(0,\beta)$ and $I_1=(\beta,1)$.

This coordinate translates the interval model of Korea Superintelligence
Labs~\cite[Section~3.1, Theorem~3.1 and Corollary~3.2]{ksl}.
For a legal word $w$ of value $i$, their coordinate $\varepsilon(w)$
satisfies $x_i=\varepsilon(w)+\alpha$: the two sides lie in $(0,1)$
and agree modulo one since $\alpha=2-\phi$ and
$\varepsilon(w)\equiv-i\phi\pmod 1$.
Thus $H_b(x)=T_b(x-\alpha)+\alpha$ for their digit maps $T_b$.
We derive the rules below to fix conventions. The new step in the
minimality argument is uniform separation by common legal suffixes.

\begin{lemma}
The output $f(i)$ is $[x_i>\beta]$. Appending a zero induces
$H_0(x)=\beta(1-x)$ on both phases. Appending a one is legal precisely
on $I_0$ and induces $H_1(x)=H_0(x)+\alpha$ there.
\end{lemma}
\begin{proof}
For $a_i=[x_i>\beta]$ the sum of the first $i$ letters is
$\lfloor(i+1)\alpha\rfloor$, by telescoping successive floors. The substituted
prefix therefore has length $B(i)=2i-\lfloor(i+1)\alpha\rfloor$.
As $(B(i)+1)\alpha=(i+1)\beta-\alpha+\alpha x_i$,
we get $x_{B(i)}=\beta(1-x_i)\in I_0$. A second letter occurs precisely
when $a_i=0$, with coordinate $H_1(x_i)\in I_1$. Thus $a$ is fixed by the
substitution, and starts in zero, so $a=f$.

List legal words of a fixed width in lexicographic order. Their ranks
starting at zero equal their values, since a one with $r$ places left skips
the subtree beginning with zero of size $F_{r+2}$. These sizes follow by
splitting into words beginning with zero or with $10$, starting with
$1,2$ for lengths $0,1$. The last-bit labels, with label zero on the empty
word, expand under the substitution when children are appended. Hence they
form a prefix of $f$. The children of rank $i$ have ranks $B(i)$ and,
when present, $B(i)+1$. This proves the digit rules at every width and
gives a legal word for every $i$.
\end{proof}

\section{An interval automaton with no mergeable pair}
For $s\ge1$ the shifted output is one on the open circular arc from
$t_{s+1}$ to $t_s$ in increasing order modulo one. Indeed
$x_{i+s}=\fr{x_i-s\beta}$. The two complementary arcs have lengths $\alpha,\beta$.
Put
\[
 \rho(m)=1+\lfloor(m-1)\beta\rfloor,\qquad
 A_s=\{\rho^j(s),\rho^j(s+1):j\ge0\}.
\]
Every orbit ends at $1$ since $1\le \rho(m)<m$ for $m>1$.
For cuts, extend the affine formula for $H_0$ to all of $(0,1)$,
including $\beta$. In particular $H_0(\beta)=t_2$. This is a convention
for computing boundaries only. No legal prefix lies on a cut.
For $m>1$ there is a unique inverse branch at $t_m$ with preimage
$t_{\rho(m)}$. To see this, write $m\beta=a+y$ where $a$ is integral,
$0<y<1$. If $y<\beta$, then $1-y/\beta=1-m+a/\beta$ has fractional
part $\fr{a\beta}$ and $\rho(m)=a$. If $y>\beta$, then
$(1-y)/\beta=(1+a)/\beta-m$ has fractional part $\fr{(a+1)\beta}$ and
$\rho(m)=a+1$. The two images are $I_0,I_1$ and $t_1$ is their boundary.

Cut $(0,1)$ at the $t_m$ for $m\in A_s$. Each open cell has constant
output and constant digit permissions. A legal digit sends it into a
single cell, since crossing a cut would put the inverse cut inside the
original cell. These cells with start cell containing $x_0$ give a
correct automaton. Density implies reachability of every cell.

\begin{lemma}\label{sep}
Any two distinct cells have a separating suffix legal from both.
\end{lemma}
\begin{proof}
First take points of two different cells in one phase. Suppose a cut
$t_m$ between them has $m>1$ and occurs at positive inverse depth $h$
from either output endpoint. Reverse those $h$ inverse steps to obtain
a suffix. All indices on that chain exceed one. Inductively the image of the starting
phase contains the current cut and lies in its phase. The prescribed
digit is legal throughout this image and maps it into the phase
containing the next cut, with that cut still interior. The affine image of the starting phase has length at most $\beta^{h+1}\le\alpha$.
It contains the selected endpoint in its interior, so cannot contain the
other there. The two images straddle the selected endpoint, as required.

If the points straddle just one output endpoint, the empty word works.
The only remaining same-phase possibility is to straddle both endpoints.
The phase $I_1$ has length $\alpha$, so this can occur only in $I_0$.
Adding $\beta$ to $t_s$ must wrap around modulo one for
$t_{s+1}$ also to lie in $I_0$. Hence $\alpha<t_s<\beta$ and
\[
       t_{s+1}=t_s-\alpha <\beta-\alpha=t_2<\alpha<t_s .
\]
Here $s\ge4$ since $t_1=\beta$, $t_2<\alpha$ and $t_3=3\beta-1>\beta$. Since $2\le \rho(m)<m$ for $m\ge3$, the cut $t_2$ occurs at
positive depth. The first argument applies to it.

Finally suppose the points are in different phases. Every $A_s$ contains
$2$, since $s+1\ge2$ and its orbit reaches $2$ before $1$. Append a zero.
This is legal from both points. Their images lie in $I_0$ on opposite
sides of $H_0(\beta)=\beta-\alpha=t_2$. They are therefore in different
cells of one phase, already treated. This last step uses no illegal input.
\end{proof}
Choose a legal prefix reaching each cell. Two such prefixes reaching
the same state of a competing machine would give identical outputs after
every common legal suffix. Lemma~\ref{sep} thus proves
$N(s)=1+|A_s|$. For $s=0$ the phases alone suffice and give different
outputs. For $s=1$ the cuts are $t_1,t_2$.

The chosen prefixes exhaust the states of any correct machine with
exactly $N(s)$ states. For $s\ge2$, taking the size count in
\cite[Remark~6.5]{ksl} as given, the same prefixes therefore witness
reachability and pairwise separation for the machine counted there
once the count in Section~4 is established.

\section{Counting the cells}
Put $T(x)=\lfloor\beta x\rfloor$ on nonnegative integers and
$M(y)=\lceil\phi y\rceil$ for positive integers. Thus $M(y)$ is the
least $x$ with $T(x)\ge y$ and $T(M(y))=y$. Denote the number of
positive terms of the $T$-orbit of $s$ by $h(s)$. Subtracting one from
each index in $A_s$ gives the union of the orbits starting at $s,s-1$.

\begin{lemma}\label{count}
For $s\ge1$ put $e(s)=\#\{j\ge0:\exists y\ge3,\ s=M^j(y)\}$.
Then $N(s)=2+h(s)+e(s)$.
\end{lemma}
\begin{proof}
The orbit of $s$ contributes $h(s)+1$ entries including zero. At each
depth $j$, $T^j(s-1)$ is either $y=T^j(s)$ or $y-1$, since successive
inputs differ by at most one after each iteration. The latter case
with $y>0$ occurs exactly at the first input reaching $y$ at that
depth, namely $M^j(y)$. When $y\in\{1,2\}$, the value $y-1$ is already
the next term of the first orbit. For $y\ge3$, $T(y)\le y-2$, so this
extra term falls strictly between consecutive terms. These gaps are
disjoint. This counts precisely $e(s)$ extra cuts.
\end{proof}

Let $J(d)$ raise by one each index in the Zeckendorf expansion of $d$,
with $J(0)=0$. We use $S_k=F_{k+2}-1$, including $S_1=1$.
\begin{lemma}\label{digit}
For $k\ge2$ and $0\le d<F_{k-1}$,
\[
                 M(S_{k-1}-d)=S_k-J(d).
\]
\end{lemma}
\begin{proof}
Put $\psi=-\beta$ and let $D$ be the set of indices in $d$. The identity
$\phi F_i=F_{i+1}-\psi^i$ gives
\[
 \phi(S_{k-1}-d)=F_{k+2}-J(d)-\phi+
                  \sum_{i\in D}\psi^i-\psi^{k+1}.
\]
For $k=2$ the identity follows from $M(1)=2$. For $k\ge3$ every index in $D$ lies between $2$ and $k-2$. The last two terms
together lie strictly between $-\beta^2$ and $\beta$. Indeed, summing
even powers starting at two gives $\beta$, and summing odd powers
starting at three gives $-\beta^2$. Each omitted tail contains a term
of magnitude at least $\beta^{k}$, more than the final correction
$\beta^{k+1}$. Thus the offset from the integer lies strictly between
$-2$ and $-1$. Taking ceilings gives the identity.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
Taking $d=0$ gives $S_k=M^{k-1}(1)$, so the first integer of height
$k$ is $S_k$. At $s=S_k$ we have $h(s)=k$ and $e(s)=k-2$ for $k\ge2$,
since the successive inverse values in the $M$ chain end in
$S_2=2,S_1=1$. This gives $2k$.

Otherwise $F_{k+1}\le s<S_k$, so $k\ge3$, $h(s)=k-1$ and
$0<d=S_k-s<F_k$. An $M$-preimage of $s$ must have length $k-1$.
Indeed $M(S_{k-2})=S_{k-1}$ and
$M(F_{k+1})\ge F_{k+2}$ by $\phi F_{k+1}=F_{k+2}-\psi^{k+1}$.
By Lemma~\ref{digit}, a preimage exists exactly when $\nu(d)\ge3$.
Indeed $d$ is in the image of $J$ exactly when its expansion has no
$F_2$ term. Decreasing the indices preserves their gaps and gives the deficit from
$S_{k-1}$, which is less than $F_{k-1}$. This can be done precisely
$\nu(d)-2$ times. Even the final preimage has length
$k-\nu(d)+2\ge3$, so its value is at least three. Counting depth
zero gives $e(s)=\nu(d)-1$. Lemma~\ref{count} finishes the proof.
\end{proof}

\begin{corollary}\label{distribution}
For each $k\ge2$ consider the entire block $F_{k+1}\le s<F_{k+2}$.
For $2\le j\le k$ exactly $F_{k-j+2}$ shifts have at least $k+j$
states. There is one shift with $2k$ states, namely $S_k$. For $2\le j<k$
the number of shifts with $k+j$ states is $F_{k-j}$. There are no
other counts. The minimum is $k+2$ and the maximum is $2k$.
The mean over this block is
\[
    \frac{1}{F_k}\sum_{s=F_{k+1}}^{F_{k+2}-1}N(s)
        = k+2+\frac{F_{k+1}-2}{F_k}.
\]
\end{corollary}
\begin{proof}
The deficits run through $0,\ldots,F_k-1$. The zero deficit gives
$2k$ states. For a positive deficit with least index $j$, the bit at
$j$ is one and the bit at $j+1$, if present, is zero. For $j\le k-2$
the remaining $k-j-2$ positions allow $F_{k-j}$ strings without
consecutive ones. For $j=k-1$ there is one choice, equal to $F_1$.
For $k=2$ the block consists only of $s=2$, with four states.

For a direct tail count, put $D_s=N(s)-k$. For $2\le j\le k$,
the condition $D_s\ge j$ means that the deficit uses only indices
$j,\ldots,k-1$, allowing the all-zero word. There are $F_{k-j+2}$
such words, including just one when $j=k$. Since $D_s\ge2$,
\[
 \sum_{s=F_{k+1}}^{F_{k+2}-1}D_s
    = 2F_k+\sum_{j=3}^{k}F_{k-j+2}
    = 2F_k+F_{k+1}-2.
\]
The sum over $j$ is empty for $k=2$. Dividing by $F_k$ proves the mean.
\end{proof}

Korea Superintelligence Labs~\cite[Remark~6.7]{ksl} report empirical
frequencies and a mean excess for $2\le s\le 20000$. On complete
blocks the proportion with $D_s=j$ tends to $\phi^{-j}$ for each
fixed $j\ge2$, by $F_{k-j}/F_k\to\phi^{-j}$. The mean excess tends
to $2+\phi$ by Corollary~\ref{distribution}.

\section{The mean up to an arbitrary shift}\label{sec:prefix-mean}

Let $k(s)$ be the number of Zeckendorf digits of $s$ without padding.
For $s\ge2$ write $D_s=N(s)-k(s)$. The last block of a sample
$2\le s\le X$ can be incomplete. We give the exact correction and
determine its full range of oscillation. We then find sharp bounds for
the difference between each upper tail count and its limiting
proportion times the sample size.

Griffiths~\cite[Lemma~3.1]{griffiths} groups positive integers
with a prescribed smallest summand by their largest summand.
Summing these groups and including the one-term expansion gives
the positive-deficit count in Corollary~\ref{distribution}.
Dekking~\cite[Theorem~2 and Section~2.9]{dekking} describes
fixed low-digit blocks by generalized Beatty sequences and gives
their densities. We use the case of a suffix of zeros.
Theorem~\ref{main} turns these digit counts into counts of actual
minimum state numbers. The reversal of the deficit within each block
and the convention at deficit zero both affect the correction.

Let $I(y)$ be the set of indices in the Zeckendorf expansion of $y$
and put $w(y)=|I(y)|$, including $w(0)=0$. For an integer $X\ge2$ set
\[
 K=k(X),\qquad a=F_{K+2}-1-X,\qquad
 H_j(X)=\#\{s:2\le s\le X,\ D_s\ge j\}.
\]
Thus $0\le a<F_K$. Write $\psi=-1/\phi$ and
$\{x\}=x-\lfloor x\rfloor$.

\begin{theorem}\label{thm:prefix-mean}
For each integer $2\le j\le K$,
\[
 H_j(X)=F_{K-j+4}-2-C_{j-2}(a),\qquad
 C_v(a)=
 \begin{cases}
 0 & a=0,\\
 1+\displaystyle\sum_{\substack{i\in I(a-1)\\i\ge v+2}} F_{i-v}
     & a>0.
 \end{cases}
\]
For $j>K$ the count is zero. Define the accumulated shortfall
\[
 R(X)=(2+\phi)(X-1)-\sum_{s=2}^{X}D_s.
\]
Then
\[
 R(X)=
 \begin{cases}
 2K+1-2\phi-\psi^{K+2} & a=0,\\
 3K-2w(a-1)-2-2\phi-\{a/\phi\}-\psi^{K+2} & a>0.
 \end{cases}
\]
Within each block $K\ge3$, the possible values of $w(a-1)$ for
$a>0$ are precisely the integers $h\ge0$ with $2h+2\le K$.
The set of subsequential limits of $R(X)/K$ as $X\to\infty$
is exactly $[2,3]$.
\end{theorem}

\begin{proof}
Let $J_v(n)$ be obtained by appending $v$ zeros to the expansion of
$n$, so $J_0(n)=n$ and $J_1(n)=J(n)$. The rank of the zero child in
the tree of legal words, computed above, is
$J(n)=2n-\lfloor(n+1)\alpha\rfloor=n+\lfloor(n+1)/\phi\rfloor$.
The Fibonacci recurrence on each summand gives
$J_{v+2}(n)=J_{v+1}(n)+J_v(n)$. In particular
\begin{equation}\label{eq:prefix-J}
 J_v(n)=F_{v+1}n+F_v\lfloor(n+1)/\phi\rfloor.
\end{equation}
Since $J(n)+1=\lfloor(n+1)\phi\rfloor$, iteration yields
$J_v(n)=\mathcal A^{\circ v}(n+1)-1$ for
$\mathcal A(n)=\lfloor n\phi\rfloor$. This is the all-zero suffix in
\cite[Theorem~2]{dekking}, with our indexing starting at $n=0$.

Through the end of block $K$, Corollary~\ref{distribution} gives
$\sum_{k=j}^{K}F_{k-j+2}=F_{K-j+4}-2$ shifts with $D_s\ge j$.
Stopping at $X$ removes the deficits $0,\ldots,a-1$ from the last
block. For $v=j-2$, exactly the deficits of the form $J_v(n)$ meet
the tail condition. Hence the number removed is
$C_v(a)=\#\{n\ge0:J_v(n)<a\}$. For $a>0$, delete the last $v$ digits
of $a-1$, padding on the left if necessary. The remaining prefix has
value $b=\sum_{i\in I(a-1),\,i\ge v+2}F_{i-v}$. Appending zeros is
always legal and is the least completion of that prefix. The ordering
of legal words by value agrees with lexicographic order at a common
width. Consequently $J_v(b)\le a-1<J_v(b+1)$, proving $C_v(a)=b+1$.
The case $a=0$ removes nothing.

Since each $D_s$ is at least two, we sum $H_j(X)$ over $3\le j\le K$
and add $2(X-1)$. Using $\sum_{i=4}^{K+1}F_i=F_{K+3}-5$ gives
\begin{equation}\label{eq:prefix-total}
 \sum_{s=2}^X D_s =
 2(X-1)+F_{K+3}-2K-1-\sum_{v=1}^{K-2}C_v(a).
\end{equation}
When $a>0$, every index of $a-1$ is at most $K-1$. Its contribution
at index $i$ to the sum of the deleted prefix values is
$\sum_{v=1}^{i-2}F_{i-v}=F_{i+1}-2$. Therefore
\begin{equation}\label{eq:prefix-correction}
 \sum_{v=1}^{K-2} C_v(a)=K-2+J(a-1)-2w(a-1)\qquad(a>0).
\end{equation}
For $a=0$ the sum is zero. Substitute
$J(a-1)=\phi a-1-\{a/\phi\}$ when $a>0$, together with
$X-1=F_{K+2}-2-a$ and $F_{K+3}-\phi F_{K+2}=\psi^{K+2}$.
This gives both formulas for $R(X)$. For $K=2$ the sums over $v$
are empty and the complete block consists of the single shift $2$, giving $R(2)=\phi$.

For $a>0$ and $h=w(a-1)$, the $i$th smallest index is at least
$2i$, as consecutive indices are forbidden. Thus
\[
   a-1\ge F_2+F_4+\cdots+F_{2h}=F_{2h+1}-1
\]
with empty sum for $h=0$. Since $a<F_K$, we have $2h+2\le K$.
Conversely, for $K\ge3$ and $2h+2\le K$, take $a=F_{2h+1}$.
Then $1\le a<F_K$ and the displayed inequality is an equality,
so $w(a-1)=h$.

This confines all limits of $R(X)/K$ to $[2,3]$.
For any $c\in[2,3]$ take $h=\lfloor(3-c)(K-2)/2\rfloor$,
$a=F_{2h+1}$ and $X=F_{K+2}-1-a$.
The second formula gives $R(X)/K\to c$.
\end{proof}

For the sample of \cite[Remark~6.7]{ksl}, $X=20000$ gives $K=21$,
$a=8656$, $w(a-1)=5$ and $J(a-1)=14004$. Equations
\eqref{eq:prefix-total} and \eqref{eq:prefix-correction} give
$\sum_{s=2}^{20000}D_s=72310$, so the mean is $72310/19999$.

\subsection{Sharp errors for the upper tails}

For an integer $j\ge3$ define the error
\[
  E_j(X)=(X-1)\beta^{j-2}-H_j(X).
\]
For fixed $j$ the complete block tail proportion tends to
$\beta^{j-2}$ by Corollary~\ref{distribution}. The error in the count stays
bounded as the sample grows, even if the threshold varies with $X$.

\begin{theorem}\label{thm:prefix-tail}
Let $v=j-2$, $L=\phi^v$, and put
\[
  \ell_v=2-\frac{2+\beta F_v}{L},\qquad
  b_v=3-\frac{3-\beta^2 F_v}{L}.
\]
For $3\le j\le K$ one has $\ell_v<E_j(X)<b_v$.
For fixed $j\ge3$ the set of subsequential limits of $E_j(X)$ as
$X\to\infty$ is exactly $[\ell_v,b_v]$.
\end{theorem}

\begin{proof}
Put $u=K-j+4\ge4$, $f=F_v$, $g=F_{v+1}$, so $L=g+\beta f$.
Let $C=C_v(a)$, $h=J_v(C)-a$ and $x=\{(C+1)\beta\}$.
As $J_v(F_{u-2})=F_K>a$, one has $0\le C\le F_{u-2}$.
For $C>0$ the inequalities $J_v(C-1)<a\le J_v(C)$ give
\begin{equation}\label{eq:prefix-step}
  0\le h<J_v(C)-J_v(C-1)=g+f[x<\beta].
\end{equation}
Indeed $\lfloor(C+1)\beta\rfloor-\lfloor C\beta\rfloor$ is one
precisely when $x<\beta$. For $C=0$ we have $a=h=0$, $x=\beta$,
so $0\le h<g$ still holds. The identity
$F_{u+v}=L F_u+\psi^u f$ follows from Binet's formula.
Theorem~\ref{thm:prefix-mean} and \eqref{eq:prefix-J} now give
\begin{align}
  L E_j(X)&=2(L-1)+\psi^u f+LC-a,\notag\\
  L(E_j(X)-\ell_v)&=h+f(x+\psi^u).
       \label{eq:prefix-gap}
\end{align}

We first control the small signed correction in \eqref{eq:prefix-gap}.
For integers $p,q$ with $1\le q\le F_{u-1}$ one has
$|q\beta-p|>\beta^u$. Otherwise, taking the product with the conjugate
would give
\[
  1\le |(q\beta-p)(-q\phi-p)|
    \le \beta^u(\sqrt5 F_{u-1}+\beta^u)
    \le \sqrt5\,\beta^2+\beta^8<1.
\]
Here the product is a nonzero integer and $F_{u-1}\le\phi^{u-2}$.
Since $u\ge4$, we have $C+1\le F_{u-2}+1\le F_{u-1}$.
Apply the estimate with $q=C+1$ and the two integers
bracketing $q\beta$. This yields $0<x+\psi^u<1$. When $x<\beta$,
we have $C>0$. Taking $q=C$ gives $\beta-x=\lceil C\beta\rceil-C\beta>\beta^u$,
so $x+\psi^u<\beta$.

If $h<g$ then the right side of \eqref{eq:prefix-gap} is less than
$g-1+f$. If $h\ge g$, equation~\eqref{eq:prefix-step} gives
$x<\beta$ and $h\le g+f-1$. In both cases
\[
  0<h+f(x+\psi^u)<g+f-1+\beta f=L(b_v-\ell_v).
\]

To recover the entire interval of limits, fix $v$ and choose an integer
$h$ between $0$ and $g-1$. As $C$ tends to infinity along suitable
subsequences, $x$ can tend to any point of $[0,1]$ by irrationality
of $\beta$. For each such $C$ put $a=J_v(C)-h$ and choose $K\ge j$
strictly increasing with $F_K>a$. Then $a>0$ for large $C$,
$X=F_{K+2}-1-a$ lies in block $K$, and \eqref{eq:prefix-step}
ensures $J_v(C-1)<a\le J_v(C)$, so $C_v(a)=C$. Since $\psi^u\to0$, the limits of the scaled
gap include $[h,h+f]$. These intervals cover $[0,g+f-1]$ because
$f\ge1$. Finally, take $h=g+f-1$ and restrict $x$ to $(0,\beta)$.
Equation~\eqref{eq:prefix-step} permits this choice, and density
gives the remaining interval $[g+f-1,g+f-1+\beta f]$.
\end{proof}

Explicit sequences approach both endpoints. For $r\ge3$ take
$K=r+v+1$ and
\[
  a=J_v(F_r-1)+[r\text{ is even}].
\]
Then $1\le a\le J_v(F_r)=F_{r+v}<F_K$. For odd $r$ we have
$C=F_r-1$, $h=0$ and $x=\beta^r$, since $F_r\beta=F_{r-1}-\psi^r$.
For even $r$ we have $C=F_r$, $x=\beta-\beta^r$ and $h=g+f-1$
by \eqref{eq:prefix-step}. Here $f,g$ have the meanings used in the
proof. In either case $u=r+3$, and \eqref{eq:prefix-gap} bounds
the distance to the corresponding endpoint by
$(f/L)(1+\beta^3)\beta^r<\beta^r$ since $f/L\le\beta$.

\begin{corollary}\label{cor:prefix-tail}
For $3\le j\le K$,
\[
 \beta^2<E_j(X)<3+\frac{\beta^2}{\sqrt5}.
\]
Allowing $j$ to vary in that range gives the whole closed interval
between these bounds as subsequential limits. Allowing all $j\ge3$
extends the interval down to zero. Every $E_j(X)$ is strictly positive.
The mean of $D_s$ over $2\le s\le X$ is strictly below $2+\phi$,
with shortfall of order $(\log X)/X$ as $X\to\infty$.
\end{corollary}

\begin{proof}
We have $1/L\le\beta$ and $F_v/L\le\beta$, so
$\ell_v\ge2-2\beta-\beta^2=\beta^2$. By Binet's formula,
\[
 b_v=3+\frac{\beta^2}{\sqrt5}
          -\frac{3+\beta^2\psi^v/\sqrt5}{L}.
\]
Thus $b_v$ approaches the asserted upper bound from below.
For $v=1,2$ the intervals of Theorem~\ref{thm:prefix-tail} are
$[\beta^2,1+\beta^2]$ and $[1,2]$. For $v\ge3$ each contains $2$,
since $\phi^v>3$. They cover every point up to the upper bound,
which is itself a limit by taking even $r\to\infty$ and $v=r$
in the explicit construction.

For $j>K$, we have $0<E_j(X)=(X-1)\beta^{j-2}<
F_{K+2}\beta^{K-1}\le\phi^2$. For fixed $t=j-K\ge1$, letting $X$
traverse the block gives a grid of spacing $\beta^{K+t-2}\to0$
with limiting endpoints
$\phi^{3-t}/\sqrt5$ and $\phi^{4-t}/\sqrt5$. The intervals for
successive $t$ meet, and $t\to\infty$ gives zero. Their union
overlaps the preceding interval, since $\phi^3/\sqrt5>\beta^2$.

Finally $\sum_{j=3}^\infty\beta^{j-2}=\phi$, so
$\sum_{j=3}^\infty E_j(X)=R(X)>0$. The order of $R(X)/(X-1)$
follows from Theorem~\ref{thm:prefix-mean} and
$K=\log_\phi X+O(1)$.
\end{proof}

\section{Ten nonnegative coordinates}
We now read the digits of the \emph{shift}, while the automata counted
by $N$ read the digits of a position. The construction below leads to
two minimal representations. We use Fibonacci-regularity in the
linear sense of a recognizable series on binary words, assigning zero
to words with consecutive ones as in~\cite[p.~2]{dmss}.
Our columns update on the left. Transposing the entire product gives
the usual row convention in reading order. The ten coordinates below
only handle legal words. The nine-coordinate construction in
Section~\ref{sec:nine} gives the zero extension and thus
an affirmative answer to Question~3 of \cite[Section 8]{ksl}.

\begin{theorem}\label{regular}
There are two fixed $10\times10$ matrices $M_0,M_1$, a column $v$ and
a row $t$, all over $\mathbb N$, such that for every legal representation
$b_1\cdots b_r$ of $s$, including arbitrary leading zeros,
\[
                 N(s)=t M_{b_r}\cdots M_{b_1} v .
\]
\end{theorem}
\begin{proof}
Let $U(s)$ be the orbit under $T$, including zero, and write
$P=|U(s)|$, $Q=|U(s-1)|$ for $s>0$. The first two cuts in a union
can be removed explicitly. For $n\ge3$,
\begin{equation}\label{two}
 N(n)=3+|U(T(n))\cup U(T(n-1))|,
\end{equation}
since $T(n)\le n-2$ and $T(n-1)<n-1$.
Classify a positive shift as $E$ or $O$ according as its expansion has
an even or odd number of trailing zeros. Equivalently $x_s>\alpha$ or
$x_s<\alpha$. Indeed $H_1$ takes values above $\beta$, whereas $H_0$
is decreasing with fixed point $\alpha$. Leading zeros fix $x_0=\alpha$.

Write $J=J(s)$ for the value after appending zero. The identity
$J=B(s)=s+\lfloor(s+1)\beta\rfloor$ gives
\[
           \beta J=s+\beta(x_s-\alpha).
\]
Thus $T(J-1)=s-1$, $T(J+1)=s$, and $T(J)$ is $s$ in class $E$ and
$s-1$ in class $O$. Indeed $-1<\beta(x_s-\alpha-1)<0$ and
$0<\beta(x_s-\alpha+1)<1$, since $0<x_s<1$,
$\beta(1+\alpha)<1$ and $\beta(2-\alpha)=1$.
For $s\ge2$, the next value $n=J+b$ is at least three. Applying
\eqref{two} and $|U(n)|=1+|U(T(n))|$ gives the following complete table
on legal extensions. In the table $N=N(s)$.
\[
\begin{array}{cc|c|ccc}
 \text{class}&b&\text{new class}&P'&Q'&N'\\ \hline
 E&0&O&P+1&Q+1&N+2\\
 O&0&E&Q+1&Q+1&Q+3\\
 E&1&E&P+1&P+1&P+3\\
 O&1&E&P+1&Q+1&N+2
\end{array}
\]
When the two images differ, their union is the original pair of orbits.
When they coincide, its size is $P$ or $Q$. This explains the two
kinds of entries in the last column.

Use two scalar coordinates $Z,L$ for values zero and one, followed by
two blocks $(1,P,Q,N)$ for $E,O$. Only one coordinate or block is active.
The initial column has $Z=1$ and all other entries zero. On a zero,
$Z$ stays fixed and $L$ maps to the $O$ block $(1,3,2,4)$, the data
for $s=2$. On a one, $Z$ maps to $L$ and $L$ maps to zero.
For each block homogenize the displayed formulas by multiplying constants
by its first entry. Send each resulting block to the indicated class,
adding contributions. These rules define the two linear maps on the full
space. Read out twice $Z$ plus three times $L$ plus the two $N$ entries.
This proves the assertion including the empty input. The construction
does not enforce the zero extension beyond the special transition
from $L$. Section~\ref{sec:nine} gives a representation that does.
\end{proof}

\section{Six coordinates on legal shift words}

A representation of dimension $a$ uses a fixed column of size $a$,
two fixed $a\times a$ digit matrices and a fixed output row as in
Theorem~\ref{regular}. We first require the value $N([w]_F)$ only
on legal shift words $w$, including the empty word and all zero
paddings. A word containing $11$ may give any value.

\begin{theorem}\label{six}
Under this requirement the minimum dimension over the nonnegative
integers is six.
\end{theorem}
\begin{proof}
Let $s\ge2$. A legal digit one in class $E$ requires a positive
even number of trailing zeros. The last zero was read in class $O$
at a shift of at least two, since the preceding word ends in zero
and has a one. The row $O,0$ of the table in Theorem~\ref{regular}
therefore gives $P=Q$ and $N=Q+2$ whenever the trailing run of
zeros is positive and even.

For a $k$-digit shift, $S_{k-1}\le s-1<S_k$, so $Q=1+h(s-1)=k$.
Write $D=N-Q$, the nonnegative excess in Corollary~\ref{distribution}.
Replace $P$ by $Q$ in the row $E,1$. On every legal extension $Q'=Q+1$.
For $E,0$ and $O,1$ we have $D'=D+1$, and for $O,0$ and $E,1$ we
have $D'=2$. We store $Q$ once and put $D$ in one of two coordinates
according to the class.

Use a column $(z,c,d,t,r,y)^\top$, initially the first unit vector.
The output is $2z+t+r+y$. The digit updates, displayed as transposed
columns, are
\begin{align*}
  \text{on 0}\quad &(z,d,c,t+c+d,2d,r+c),\\
  \text{on 1}\quad &(0,z+c+d,0,t+c+d+z,z+2c+d+y,z).
\end{align*}
Leading zeros fix the initial column, whose output is two. The first
one gives $(0,1,0,1,1,1)^\top$, of output three. Its only legal next
digit is zero, giving $(0,0,1,2,0,2)^\top$ for $s=2$. For $s\ge2$
the invariant is
\[
 \begin{array}{c|c}
 E &(0,1,0,Q,D,0)^\top\\
 O &(0,0,1,Q,0,D)^\top .
 \end{array}
\]
Indeed a zero interchanges the two classes and a legal one selects $E$.
Substitution in the updates gives exactly the four rules for $D'$,
so the output is $Q+D=N(s)$. This proves the upper bound.

For a lower bound take prefixes and suffixes in the orders
\begin{align*}
 p&\in(\varepsilon,1,10,100,101,1001),\\
 q&\in(\varepsilon,0,00,01,001,010).
\end{align*}
Every concatenation $pq$ is legal because every nonempty suffix starts
with zero. Theorem~\ref{main} gives the entire matrix
\[
 \mathcal H_6=(N([pq]_F))_{p,q}=
 \begin{pmatrix}
 2&2&2&3&3&4\\
 3&4&5&6&6&8\\
 4&5&7&6&9&8\\
 5&7&7&9&8&11\\
 6&8&7&10&8&12\\
 6&8&8&10&9&12
 \end{pmatrix}.
\]
The successive leading principal minors are $2,2,2,-9,2,-1$.
A representation of dimension $a$ gives a column $v_p$ after $p$
and a linear functional $t_q$ for the suffix $q$ followed by output.
Then $(\mathcal H_6)_{p,q}=t_qv_p$, so $\mathcal H_6$ factors through $a$ coordinates.
Over the rationals it has rank six. Every nonnegative integer
representation gives a rational one, whence $a\ge6$.
\end{proof}

\section{Nine coordinates for the zero extension}\label{sec:nine}

The preceding six coordinates give the value five on $11$.
Now put $A(w)=N([w]_F)$ if $w$ is legal, and $A(w)=0$ if it
contains $11$, following Du, Mousavi, Schaeffer and Shallit
\cite[p.~2]{dmss}. In particular $A(\varepsilon)=2$.

\begin{theorem}\label{nine}
The minimum dimension of a linear representation of $A$ over
the nonnegative integers is nine.
\end{theorem}
\begin{proof}
Use a column $(z,l,e,o,r,x,y,u,v)^\top$, initially the first
unit vector. For a legal shift, $z,l$ indicate the values zero and
one. At values at least two, $e,o,r$ indicate a positive even,
odd or empty final run of zeros, respectively. Set
\[
 x=(e+o)Q,\qquad y=o(N-Q),\qquad u=rQ,\qquad v=r(N-Q).
\]
Take these four entries to be zero at values zero and one.
The following linear maps update the column on digits zero and one,
respectively. We display the transposed columns.
\begin{align*}
 \text{on 0}\quad &(z,0,o,e+r+l,0,\ x+o+e+u+r+2l,\ 3e+v+r+2l,0,0),\\
 \text{on 1}\quad &(0,z,0,0,o+e,0,0,\ x+o+e,\ y+o+2e).
\end{align*}
For $e=1$, the identities $P=Q$ and $N=Q+2$ proved above
give $N'-Q'=3$ on zero and $2$ on one. In class $o$ a zero
creates class $e$ with $Q'=Q+1$, while a one creates class $r$
with $N'-Q'=N-Q+1$. In class $r$ a zero creates class $o$
with the same increment in the difference. From value one a zero
gives $Q'=2$ and $N'=4$. The initial state loops on zero, and
a one there selects $l$. This proves the invariant by induction.
The scalar output is
$2z+3l+2e+x+y+u+v$.
The first digit completing $11$ acts on class $l$ or $r$
and sends the whole column to zero. Thus all inputs are covered.

For the lower bound take the submatrix $\mathcal H_9=(A(pq))_{p,q}$ of
the Hankel matrix. Its rows and columns use the words below in
reading order.
\begin{align*}
 p&\in(\varepsilon,1,10010,100,10101,1000,1001,1010,10001),\\
 q&\in(\varepsilon,010,0,01,00,1001,100,001,101).
\end{align*}
The recurrence gives
\[
 \mathcal H_9=\begin{pmatrix}
2&4&2&3&2&6&5&3&6\\
3&8&4&6&5&0&0&6&0\\
8&11&8&9&10&11&10&12&14\\
5&11&7&9&7&9&8&8&10\\
10&16&12&14&9&0&0&10&0\\
7&10&7&8&9&10&9&11&13\\
6&12&8&10&8&0&0&9&0\\
8&10&7&8&9&10&9&11&14\\
9&15&11&13&9&0&0&10&0
 \end{pmatrix}.
\]
Its determinant is one. For a reproducible check, fraction-free
elimination without swaps gives successive leading minors
$2,4,10,3,1,-82,28,-8,1$. Any representation of dimension $a$
factors $\mathcal H_9$ through $a$ coordinates by pairing each column after
$p$ with the linear functional for $q$. Hence $a\ge9$ over the
rationals and in particular over the nonnegative integers.
\end{proof}

\begin{corollary}\label{rings}
Let $R$ be a commutative ring with $1\ne0$, in particular any field.
Replace each prescribed count $n$ by $n\cdot1_R$. The minimum
dimensions over $R$ are six on legal shift words and nine for the
zero extension.
\end{corollary}
\begin{proof}
Apply the natural map from the nonnegative integers to the two
representations. Each prescribed output is preserved under this map.
For the lower bounds, the determinants of $\mathcal H_6$ and $\mathcal H_9$ become
$-1_R$ and $1_R$, respectively. Over a commutative ring, a
square matrix factoring through fewer coordinates has zero determinant
by the Cauchy--Binet formula. Thus neither dimension can decrease.
\end{proof}

\section{Coefficients in a commutative semiring}\label{sec:semiring}

Let $R$ be a commutative semiring with identity, $0\ne1$. Write
$\bar n=n\cdot1_R$. Compute the minimum state count in $\mathbb N$
first, and then use $\overline{N(s)}$ as the prescribed output on legal
shift words. Let $d_L$ and $d_0$ be the respective minimum dimensions
when illegal shift words are unconstrained and when they must score
zero. We allow dimension zero, whose output is always zero.

\begin{theorem}\label{semiring}
The following conditions suffice for the indicated dimensions.
\[
\begin{array}{l|cc}
\mbox{\normalfont Condition in } R &d_L&d_0\\ \hline
\bar n\ne\overline{n+1}\mbox{\normalfont\ for every }n\in\mathbb N &6&9\\
\bar3=\bar4 &1&2\\
\bar3\ne\bar4\mbox{\normalfont\ and }\bar4=\bar5 &2&2
\end{array}
\]
In general $d_L=1$ if and only if $\bar3=\bar4$.
\end{theorem}

\begin{proof}
The natural map into $R$ gives the upper bounds six and nine.
To prove the first row, write $E(H)$ and $O(H)$ for the sums of the
products $\prod_j H_{\sigma(j),j}$ over even and odd permutations,
respectively. For an $m$ by $m$ matrix $H=BC$ factoring through
$a<m$ coordinates, one has $E(H)=O(H)$ in $R$. This is an instance
of the semiring transfer principle of Akian, Gaubert and Guterman
\cite[Theorem~3.3 and Example~3.7]{agg}. Here is a direct argument.

Expand each product by choosing an intermediate index $u(j)$ in
each column. Fix the entire choice $u$. Two columns $j,k$ have the
same intermediate index. Pair each permutation $\sigma$ with the one
obtained by exchanging $\sigma(j)$ and $\sigma(k)$. This reverses
parity and preserves
\[
       \prod_i B_{\sigma(i),u(i)} C_{u(i),i}
\]
by commutativity. The pairing proves the identity without subtraction,
including the empty sum case $a=0$. For the two integer matrices we have
\[
\begin{array}{c|rr}
H&E(H)&O(H)\\ \hline
\mathcal H_6&16\,586\,820&16\,586\,821\\
\mathcal H_9&4\,710\,065\,655\,516&4\,710\,065\,655\,515
\end{array}
\]
Only the differences matter. Each determinant is a unit in
$\mathbb Z$, so these natural numbers are consecutive. Their images
in $R$ differ under the first hypothesis. The same prefix and suffix
factorizations as before now give the claimed lower bounds.

For the remaining cases note two consequences of
$\bar r=\overline{r+1}$ for some natural number $r$. First, all
numerals from $r$ onwards coincide, by repeated addition of one.
Second, every positive numeral is nonzero. If $\bar n=0$ with
$n>0$, adding $\overline{r(n-1)}$ to both sides gives
$\overline{rn}=\overline{rn+1}$. Since $\overline{rn}=\bar r\,\bar n=0$,
we obtain $0=\bar1$, a contradiction. In particular the empty-word output $\bar2$ excludes
dimension zero under either of the last two hypotheses.

In dimension one, commuting the two digits forces equal outputs on
$01$ and $10$, whose counts are $3$ and $4$. Conversely, when
$\bar3=\bar4$, start with $\bar2$, multiply by $\bar2$ at each one
and act by the identity at zero. Read the scalar itself. On seeing
the first one it becomes $\bar4=\bar3$ and thereafter stays there,
as required for all positive shifts.

For the zero extension a scalar would also agree on $101$ and $110$.
The first value is nonzero whenever $\bar4=\bar5$, while the second
must be zero. To attain dimension two under that equality, start at
$(1,0)$ and use
\[
   M_0(x,y)=(x+2y,0),\qquad M_1(x,y)=(0,x),\qquad t(x,y)=2x+3y.
\]
Work over the natural numbers before mapping into $R$. A legal word
has one active coordinate, the first for a final zero or the empty
word, the second for a final one. A forbidden pair annihilates the
vector. The magnitudes at shifts zero and one are both one, giving
outputs two and three. At larger shifts the first one is followed
by a zero, doubling the magnitude. It cannot decrease on legal
continuations, so the output is at least four. This suffices by
Theorem~\ref{main}. Since $\bar3=\bar4$ implies $\bar4=\bar5$, the
construction covers both lower rows.
\end{proof}

The first row includes every nonzero commutative ring, even in positive
characteristic. It also includes $\mathbb N\cup\{\infty\}$ with the
usual extended operations and $0\cdot\infty=0$. A unital map from
this semiring to a nonzero ring is impossible, since
$\infty+1=\infty$. For examples of the last two rows, project each
natural number $n$ to $\min(n,c)$, with both operations capped at
$c$. The second row applies for $1\le c\le3$ and the third for $c=4$.
The capped semiring at $c=5$ admits a separate argument.

\begin{theorem}\label{capfive}
Over $R_5=\{0,1,\ldots,5\}$ with addition and multiplication capped at five,
the minima are $(d_L,d_0)=(2,3)$.
\end{theorem}
\begin{proof}
On legal words the required values at zero, one and two are $2,3,4$.
All shifts at least three have at least three digits and hence score five
after capping. For $d_L$, use initial vector $(1,0)$, output $2x+y$ and
\[
  M_0(x,y)=(x,2y),\qquad M_1(x,y)=(x,x+y).
\]
Leading zeros fix the vector. The first one gives $(1,1)$, the next legal
digit gives $(1,2)$, and the next gives second coordinate at least three.
That coordinate can never subsequently decrease. A scalar would identify
$01$ and $10$, whose outputs differ.

For $d_0$, start at $(1,0,0)$ with output $2z+3l+4m$ and use
\[
  M_0(z,l,m)=(z,0,l+2m),\qquad M_1(z,l,m)=(0,z+2m,0).
\]
After the first one and the next zero we successively obtain the second
and third unit vectors. The next legal digit doubles the active magnitude,
which then stays at least two. Two consecutive ones kill the vector.

For the lower bound use the following submatrix of the Hankel matrix.
Rows are prefixes and columns are suffixes, in the displayed orders.
\[
\begin{array}{c|ccc}
 &\varepsilon&1&0\\ \hline
 \varepsilon&2&3&2\\
 1&3&0&4\\
 10&4&5&5
\end{array}
\]
Any representation in dimension at most two factors this matrix into a
three-by-two and a two-by-three matrix over $R_5$. Indeed the left factor
records the two coordinates after each prefix and the right factor records
the two output weights of each suffix. Smaller representations can be
padded by zero. Every entry is an ordinary nonnegative dot product
capped at five.

The middle row of the left factor is nonzero, and so is the middle
column of the right factor. Their dot product vanishes. After swapping
coordinates the middle row therefore has the form $(a,0)$.
The first and last entries of that row are three and four, both below
the cap. Hence $a$ divides both, giving $a=1$ and first coordinates
three and four for the outer columns. To obtain the upper left entry
two, the first row of the left factor must be $(0,y)$. Now $y$ divides
two and three, so $y=1$. The second coordinates of the outer columns
are both two. Finally the last row $(r,s)$ satisfies $3r+2s=4$,
so $r=0$ and $s=2$. Its last output is four, contradicting five.
\end{proof}
This result concerns the concrete capped semiring. The factorization obstruction only uses eight entries.

\paragraph{Minimality within this block.}
The lower middle entry was unused. In fact exactly two of the $2^9$
selections of entries exclude a two-coordinate factorization. These
are the eight entries used above and the full matrix. To see this,
delete any required cell $(i,j)$, indexed from one. The table gives
the three left rows followed by the three right columns. Each pair
$ab$ denotes $(a,b)$. Taking capped dot products recovers every
entry except the deleted cell, including the lower middle entry.
\[
\begin{array}{c|ccc|ccc}
(i,j)& A_1&A_2&A_3&B_1&B_2&B_3\\ \hline
(1,1) & 01 & 10 & 04 & 31 & 03 & 42\\
(1,2) & 02 & 10 & 11 & 31 & 05 & 41\\
(1,3) & 01 & 10 & 02 & 32 & 03 & 43\\
(2,1) & 01 & 10 & 12 & 02 & 03 & 42\\
(2,2) & 01 & 11 & 21 & 12 & 13 & 22\\
(2,3) & 11 & 03 & 31 & 11 & 30 & 20\\
(3,1) & 01 & 10 & 03 & 32 & 03 & 42\\
(3,3) & 01 & 10 & 02 & 32 & 03 & 42\\
\end{array}
\]
Every other feasible selection is obtained by further deletions.
This is a statement about this block alone. The local check in
\texttt{CapFiveHankel.lean} proves both directions over representatives in
$\{0,\ldots,5\}$. The passage from automata to factorizations and
the upper constructions remain paper arguments.

\section{Formal proof and finite checks}\label{sec:formal}
Six linked snapshots provide separate comparisons in Lean~4.35.0.
The links below identify the pinned commits and we specify the
formal targets for each result. Their recorded axiom audits allow
only \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}.
The solutions share modules, so target counts describe the interfaces
and do not measure independent discoveries.
The Lean development uses the last Zeckendorf digit for $f$, as in
\cite[Section~2]{ksl}. The equivalence with the substitution convention
is also proved in Lean. Stored lists put the units digit first. The run
recurses on the tail before taking the head transition. A legal input
must produce the prescribed output from the initial state. States are
numbered by $\operatorname{Fin}(n)$.

To check the substitution directly, let $W_r$ be the $r$th iterate of
$0$ under the substitution. Then $W_{r+2}=W_{r+1}W_r$ and $|W_r|=F_{r+2}$.
For a position $i<F_{r+2}$, moving from $W_r$ into the second block of
$W_{r+2}$ adds $F_{r+3}$ to $i$. In a padded $r$-digit representation
this prepends $10$, leaving the last digit unchanged (zero on the empty
word). Induction from $0$ and $01$ proves the agreement at every position.

The proof of minimality uses equal-state implications. If legal prefixes
reach the same state, their outputs agree after every common legal suffix.
For $s\ge2$, contraction forces two such points in one phase to
lie on the same side of every positive-depth cut in that phase.
In particular $t_2$ occurs at positive depth. Appending zero maps
opposite phases to opposite sides of $t_2$, forcing the same phase.
The cuts $t_1,t_2$ leave gaps of length at most $\alpha$, so equal
outputs force agreement at both output endpoints. The two small
shifts are treated separately. For reachability,
iteration of the inverse digit maps gives legal approximants with error
tending to zero, so no equidistribution theorem is needed.

The formal count uses a second recurrence. For a length-$k$ shift with
$k\ge3$, write the deficit in $k-2$ digits as a prefix of value $u$
followed by $b$. Put $y=S_{k-1}-u$ and $m=s+b=S_k-J(u)$.
In \texttt{Jump.lean}, the two consecutive floors $T(m),T(m-1)$
are $y,y-1$. When $b=1$, legality also gives $T(m-2)=y-1$.
Equation~\eqref{two} now gives $N(y)+2$ for $b=0$ and
$3+|U(y-1)|=k+2$ for $b=1$, since
$S_{k-2}\le y-1<S_{k-1}$. The base $s=2$ has four states.
This accounts for the all-zero deficit as well.

The five comparisons in \href{https://github.com/Ranbaixin/tribonacci-shift-complexity/tree/39effc94c79cf8218fb2514ee0cf3827a934e4cc/results/fibonacci-msd}{F1} in the namespace \texttt{FibShift} are
\texttt{exact\_msd} for $s\ge2$, \texttt{small\_msd} for zero and one,
\texttt{fibonacci\_regular} for Theorem~\ref{regular},
\texttt{morphic\_word} for the digit interpretation, and
\texttt{exact\_domain} for the following robustness property.
Even if every illegal input must have undefined run, the same minimum
holds at every shift. Indeed, legal representatives of each state agree
on the last digit by the cut $t_1=\beta$. A second consecutive one therefore
forces a missing transition. The two-state machine at shift zero also
rejects at that first forbidden pair. A missing run remains undefined
on every extension, and the state-count lower bounds use only continuations legal from
both position prefixes.

Each dimension result over the nonnegative integers is formalized
as \texttt{minimal\_dimension} in its own namespace. Both proofs
extend the fifteen modules of the
\href{https://github.com/Ranbaixin/tribonacci-shift-complexity/tree/39effc94c79cf8218fb2514ee0cf3827a934e4cc/results/fibonacci-msd}{five-target development}.
\begin{center}\small
\begin{tabular}{@{}lll@{}}
\textbf{Result} & \textbf{Namespace} & \textbf{Additional modules}\\ \hline
\href{https://github.com/Ranbaixin/tribonacci-shift-complexity/tree/3ecc8af29d8cb07049d3b1058da9cb42ffe9fbab/results/fibonacci-ring}{F3}, Theorem~\ref{six} & \texttt{FibShift.LegalSeries}
 & \texttt{LegalDigits}, \texttt{LegalRank}\\
\href{https://github.com/Ranbaixin/tribonacci-shift-complexity/tree/ede20e6a9c08dd05a027da039ea859802c85f6d4/results/fibonacci-nine}{F2}, Theorem~\ref{nine} & \texttt{FibShift.ZeroExtension}
 & \texttt{ZeroDigits}, \texttt{Hankel}
\end{tabular}
\end{center}
\noindent
For each lower bound the Lean proof verifies a right inverse
modulo two. It recovers all $2^a$ binary combinations of the $a$
prefix columns from the suffix responses, with $a=6$ or $9$.
In the six-dimensional case it checks legality of every concatenation.

The \href{https://github.com/Ranbaixin/tribonacci-shift-complexity/tree/3ecc8af29d8cb07049d3b1058da9cb42ffe9fbab/results/fibonacci-ring}{combined development}
has three formal targets. The first is \texttt{minimal\_dimension}
in \texttt{FibShift.LegalSeries} for Theorem~\ref{six}. The other
two are \texttt{minimal\_legal} and \texttt{minimal\_zero} in
\texttt{FibShift.Over} for Corollary~\ref{rings}. For the latter two, Lean verifies integer right
inverses for the two matrices and transports them to $R$. The suffix
responses then recover the coefficients of every linear combination
of the prefix columns. This gives a linear injection of $R^6$ or
$R^9$ into the coordinate space of any competing representation.

The \href{https://github.com/Ranbaixin/tribonacci-shift-complexity/tree/4519c5a357499249b727accfb11424924063e07b/results/fib-distribution}{complete block development (F4)}
has six targets in \texttt{FibShift.Distribution} for
Corollary~\ref{distribution}. The theorems
\texttt{bounds}, \texttt{endpoints} and \texttt{last\_iff} give
the bounds, attainment and the unique maximum. The theorems
\texttt{tail} and \texttt{frequency} give the two counts in their
stated ranges, and \texttt{total} proves
\[
 \left(\sum_{s=F_{k+1}}^{F_{k+2}-1}N(s)\right)+2
    =(k+2)F_k+F_{k+1}.
\]

The \href{https://github.com/Ranbaixin/tribonacci-shift-complexity/tree/91e939f73808391b7521237fceb88a0fe1583f18/results/fibonacci-prefix}{prefix development (F5)} compares three further theorems in this namespace. The theorem \texttt{all\_prefixes} gives the integer tail
counts and excess sums in Theorem~\ref{thm:prefix-mean} for every
$X\ge2$. In the incomplete case it supplies a legal word $z$ of length
$K-2$ representing $a-1$. Dropping its first $v$ entries in stored
order gives a word of value $C_v(a)-1$. Evaluating $z$ with first weight
$F_3$ gives $J(a-1)$, and counting its ones gives $w(a-1)$. Thus its
sum identity reads
\[
  \sum_{s=2}^X D_s+3(K-2)+J(a-1)+5
    =2(X-1)+F_{K+3}+2w(a-1).
\]
The theorem \texttt{outside} gives zero counts for $j>K$, and
\texttt{cutoff\_weights} gives the exact range $2h+2\le K$ for
$K\ge3$ and incomplete blocks. Division to obtain means, the real
formula for $R(X)$, sharp bounds for $E_j(X)$, and all limiting
statements are deductions on paper.

The \href{https://github.com/Ranbaixin/tribonacci-shift-complexity/tree/333ed3351e4d861eb4aee74f33034c6c95802286/results/fib-threshold}{semiring development (F6)} compares five results in
\texttt{FibShift.Over}. The theorems \texttt{legal\_separated} and
\texttt{zero\_separated} give the first row of Theorem~\ref{semiring}.
The adjacent-numeral hypothesis itself implies nontriviality.
The target \texttt{one\_iff} gives the full scalar criterion,
\texttt{legal\_two} handles the last row on legal inputs, and
\texttt{zero\_low} covers both lower rows for the zero extension.
The proof uses integer right inverses and separate permutation sums.
The exact large sums displayed here, the examples of coefficient
systems and the observation about maps to rings are supplementary
calculations or deductions on paper.

\paragraph{Reproducibility.}
In finite tests we compare a substitution-window machine and
the interval machine on all continuations for each shift from 0 through
4096. We check the digit and linear counts and all 714,679 unordered
pairs of live states across these shifts. The pair test propagates
distinguishability backwards using only transitions defined on both
sides. These are finite consistency checks. A separate
integer test compares the ten coordinates with orbit sizes and their union
for every shift through one million.

Two further scripts recompute the displayed minors from the digit
formula. The six-coordinate check also constructs substitution windows
for the 21 shifts in $\mathcal H_6$ and verifies common legal separators across
classes. It tests all 121,391 legal words of length at most 22 and
the complete blocks of lengths 2 through 22. A separate check computes
the tail counts, extrema and exact means on those blocks directly from
orbit unions. The nine-coordinate check tests all 262,143 binary
words of length at most 17.

For arbitrary cutoffs a further script checks every $X$ from $2$ through
$46\,367$, including $852\,340$ pairs $(X,j)$ with $3\le j\le K$.
It builds the counts from orbit unions, compares the formulas for
$H_j(X)$ and $R(X)$, and verifies the strict bounds in
Theorem~\ref{thm:prefix-tail}. It also checks examples along the
subsequences approaching specified limit points. Arithmetic in
$\mathbb Z[\beta]$ is exact throughout.

The script, \texttt{threshold.py}, builds both minors from
orbit unions and accumulates the two permutation sums by subsets of
columns. It checks the two small constructions in the stated capped
semirings on inputs of length at most 17, restricting the scalar
test to legal words.

\paragraph{A second finite test.}
The local program \texttt{anc/check.py} constructs output letters by
substitution and considers every legal prefix of a fixed width. First
group prefixes by their outputs on the empty suffix and on all
nonempty legal suffixes beginning with zero of length at most that
width. Each is legal after every legal prefix. Within a group take one representative for each distinct full
suffix vector among prefixes ending in zero. If the group has none,
keep a single prefix ending in one. Any two retained representatives
then have a common legal continuation separating them. At fixed length,
the suffixes form a consecutive block of ranks, which permits direct
comparison of substrings of the substituted word. This procedure attains
the predicted count for all $0\le s\le512$, with widths at most 14
and covers $53\,372$ unordered pairs in total. It exports individual
suffix witnesses only for $s=0,1,10,100,512$. In a separate run at width 14,
\texttt{generate.py} saved a common legal suffix for each of the
$53\,372$ pairs over all 513 shifts. The verifier \texttt{verify.py} checked
the concatenations using the floor formula of Section~2 with integer
square roots. The longest saved suffix has length 12.
These files are local to the project. These finite lower bounds
do not use the cut construction. The program checks the two cap-five
upper constructions by reachability and tests a reduced family of
two-coordinate representations. The general lower bound at cap five
uses the eight-entry obstruction in Section~9. Independently,
\texttt{cap\_check.py} enumerates $36^3$ left factors. With the left
factor fixed, each right column can be chosen separately from 36
possibilities. Keeping every subset of jointly satisfied cells gives
510 feasible patterns. These program names identify the local tests.

\paragraph{A second implementation of the interval method.}
Starting from the two output boundaries and the phase boundary,
\texttt{audit.py} closes the partition under inverse affine branches
in $\mathbb Z[\beta]$, without using the digit formula to build it.
It checks each edge and reachability, then refines output classes
within phases and tests across phases using the output and the
zero successor. This separates all $1\,664\,905$ pairs for
$0\le s\le8191$ and all $601\,074$ pairs in 126 further boundary
tests at 14 selected lengths from 21 to 128. The script also checks the cutoff formulas
through $8191$. The program \texttt{coeff.py} rebuilds both minors,
sums the permutation products directly and checks the two cap-five
constructions by a joint reachability search. These finite tests do
not establish the asymptotic claims.

\section*{Scope of the formal evidence}
The state formula and zero-extended dimension are separately registered. F3--F6 are cited as pinned source trees. Theorem~\ref{capfive} is outside the registered targets. The local Lean result \texttt{CapFive.criterion} covers only the displayed finite factorization problem.
The two entries below concern F2 and F1, respectively. Section~10 identifies all six source trees and their targets.
\begin{itemize}\small
\item \href{https://palomar-registry.org/entry.html?id=PALOMAR-2026-12-23-000027&version=1}{12-23-000027} The zero-extended state complexity of Fibonacci shifts has least linear dimension nine
\item \href{https://palomar-registry.org/entry.html?id=PALOMAR-2026-12-23-000029&version=1}{12-23-000029} Common suffixes and the exact state complexity of Fibonacci shifts
\end{itemize}
\section*{Author contributions and use of AI}
\small
Xiao Yichen chose the problem, directed and organized the research, maintained
the project, managed verification and oversees dissemination. The author
personally checked only parts of the work.

AI systems developed the mathematical arguments and wrote the paper.
OpenAI Codex also worked on Lean proofs, computational checks and references.
Earlier exploration in the wider project used DeepSeek and MiMo.
No independent human peer review is claimed.

\noindent\textbf{License.}
\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}
for the article and its LaTeX source only.
\end{document}